\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.04in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{microtype,booktabs,array,tabularx,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142D41}
\definecolor{teal}{HTML}{00655D}
\definecolor{rust}{HTML}{9D411E}
\definecolor{faint}{HTML}{EBF4F3}
\hypersetup{colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal,
 pdftitle={A holographic facet without an unscaled integer contraction},
 pdfsubject={An eight-party example and exact certificates}}
\setlist{leftmargin=1.65em,itemsep=.15em,topsep=.35em}
\newcommand{\HEC}{\mathcal H}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\newcommand{\maptype}[3]{(\mathsf{#1},\mathsf{#2},\mathsf{#3})}
\newcommand{\heading}[1]{\par\smallskip\noindent{\sffamily\bfseries\color{ink}#1.}\enspace}
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{5pt}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\color{teal}\small\bfseries
RESEARCH NOTE
\hfill DECEMBER 2026}\par
\vspace{5pt}
\noindent{\color{teal}\rule{\linewidth}{1.1pt}}\par
\vspace{9pt}
\noindent{\sffamily\bfseries\color{ink}\fontsize{24}{28}\selectfont
A holographic facet without an\\unscaled integer contraction\par}
\smallskip\noindent Suhanraj Thirumal\quad\small{\href{https://orcid.org/0009-0000-6586-3171}{ORCID 0009-0000-6586-3171}}\par\normalsize\medskip

\noindent\textbf{Abstract.}
We exhibit a facet of the eight-party static graph entropy cone with no integer contraction at its primitive coefficients. The obstruction already holds on realizable inputs with all repeated left terms merged and all right coefficients split into units. It therefore survives every integer partition of the coefficients and every choice of purifier. Three midpoints of a tetrahedron configuration give a combinatorial contradiction. A table at multiplier two proves validity, and 254 tight graphs give a minor of determinant \(9\cdot 2^{270}\). The result persists under zero-lifting to every \(n\ge8\).

\section{An eight-party counterexample}\label{sec:answers}
Grimaldi, Headrick, Hubeny and Shteyner ask in \cite[\S9]{real} whether a primitive holographic entropy inequality can fail to admit an integer contraction map. Here \emph{primitive} means that the inequality defines a facet. We take the integral normal of this facet with coprime entries, so the question is about scale one.

Use named terminals \(A,\ldots,H\) and purifier \(O\). Write \(ABC\) for \(S(ABC)\), and similarly for the other terms. Define \(T_8=L_8-R_8\) by
\begin{align*}
 L_8={}&ABC+2ADE+2AFG+CDG+CEF+2CEG+ABCH\\
 &+ABEG+ACDG+ACEF+BDFH+BDGH+BEFG\\
 &+2BEFH+2BEGH+CDFH+CEGH+2DEFG+2ABDFH\\
 &+ABEGH+ACDGH+ACEFH+BCDEF+BCDEG\\
 &+3BCDFG+3BCEFG+BCFGH,\\[2pt]
 R_8={}&B+3C+2E+3G+AB+2AD+2AF+BH+CD+CE+CH\\
 &+2DF+2DG+2EF+EG+FH+ABH+BDH+BEF+BEG\\
 &+BEH+EGH+3ACEG+3BCFG+ABDGH+ABEFH\\
 &+ACDFH+BEFGH+4BCDEFG+BCDFGH+BCEFGH\\
 &+2ABCDEFGH .
\end{align*}

\begin{thm}\label{thm:main}
The inequality \(T_8\ge0\) defines a facet of the graph entropy cone \(\HEC_8\). At scale one it has no integer contraction on the realizable domain or on the full cube for any positive-integer partition of its coefficients. The least multiplier with unit output bits on the realizable domain is two.
\end{thm}

\noindent The normal has 27 positive and 32 negative entries of total magnitudes 38 and 50. Every Bell value vanishes. A single occurrence of \(ABC\) witnesses coprimality.
\clearpage

\section{Conventions and exact reductions}\label{sec:maps}
Let \(T=\{A,B,\ldots,O\}\) consist of \(n\) named terminals and a purifier \(O\). A graph has these terminals, optionally other vertices, and nonnegative undirected edge capacities. The entropy \(S(I)\) is the minimum cut capacity with precisely the terminals in \(I\) on one side. Thus \(S(I)=S(T\setminus I)\) and \(S(\varnothing)=0\). We work with the cone \(\HEC_n\) of graph entropy vectors \cite{bao,avis}, in the \(2^n-1\) coordinates indexed by the nonempty subsets avoiding \(O\). Juxtaposition denotes union of parties. In formulas listing normals we suppress \(S\).

Orient every split away from \(O\), cancel common terms and collect identical terms. Write
\[
 Q(S)=\sum_I q_I S(I)
   =\sum_{i=1}^a \alpha_i S(X_i)-\sum_{j=1}^b\beta_jS(Y_j),
 \qquad \alpha_i,\beta_j\in\ZZ_{>0}.
\]
The inequality is \(Q(S)\ge0\). For a facet test divide the coefficients by their positive gcd. We use \emph{facet} for geometric primitivity, and \emph{primitive coefficients} for gcd one. We keep actual integer coefficients in statements about addition and divisibility.

\begin{defn}[Integer contraction, {\cite[\S2.3]{real}}]
A presentation replaces each positive or negative magnitude by a list of positive integer parts, each carrying the same region. Denote the displayed weights by \(l_i,r_j\). The occurrence words \(p_t,q_t\) record membership of \(t\in T\) in the displayed left and right regions. On a domain \(D\) of left bit strings containing the pins, an iCM is a bit-valued word map \(f\) with
\[
 f(p_t)=q_t\quad(t\in T),\qquad
 \sum_j r_j\,|f_j(x)-f_j(z)|\le\sum_i l_i\,|x_i-z_i|
 \quad (x,z\in D).
\]
The purifier pins are zero. The default domain is the entire left Boolean cube. A merged coordinate uses one bit at full weight. A unit block uses that many independent bits.
\end{defn}

The numbers \(\ell_t=\sum_{I\ni t}q_I\) and
\(b_{tu}=\sum_I q_I|\ind_{t\in I}-\ind_{u\in I}|\)
are the signed terminal masses and Bell values, respectively. The latter are evaluations on the unit edge \(tu\). In particular \(b_{tO}=\ell_t\). Balance means \(\ell_t=0\) for every named terminal, and superbalance means all \(b_{tu}=0\). Pin distances then agree. Purifying in a different terminal or relabeling acts by coordinate permutations and flips on both cubes. Those are isometries, and they preserve the domain described next.

\subsection{Realizable inputs}
For each coordinate choose its region if its bit is one, its complement in \(T\) otherwise. A word is \emph{realizable} if these chosen sides intersect pairwise. Equivalently, disjoint regions cannot both be on, an active region forces every superset on, and copies of one region agree. The remaining pair of choices, two complements, always contains \(O\).

To see why this is the relevant domain, choose for each terminal set the inclusion-minimal minimizing shore. The intersection and union cut bound ensures uniqueness and nesting. For disjoint terminal sets use the cut bound on the two differences. In detail, the two differences are feasible, their total cost is at most the sum of the two minima, and minimality forces the original shores to be disjoint. Every graph vertex therefore has a realizable word. Applying \(f\) at each vertex gives feasible output shores. Summing contraction over edges with their capacities proves validity, including when the output has repeated terms.

Conversely, pairwise consistency implies that each prescribed pair of bits occurs at a terminal. Any consistent prescription on \(m\ge3\) coordinates can be obtained by taking a coordinatewise majority of three words satisfying it except possibly at three different single coordinates, one exception per word. Induction gives a ternary tree with terminal leaves. Give all tree edges unit capacity, identifying equal terminal labels. In each cut problem, a subtree sends its majority value to its parent. Indeed forcing the subtree root to its other value costs at least one, so a single parent edge incurs precisely the disagreement cost with its preferred value after minimizing. Induction from the leaves gives a unique preferred value at the top, since the vote has odd size. This realizes the word, with the trivial one-coordinate and empty prescriptions handled directly.

\subsection{Which direction is stronger?}
Merging a left block restricts a map to a diagonal isometric subcube. Splitting a right block repeats the output bit isometrically \cite[\S2.4]{real}. Consequently merged left and unit right give the most permissive test among these integer partitions. On the realizable domain all left partitions are equivalent. Adding new pairs of terms or allowing arbitrary rational subdivisions goes beyond this comparison.

For a unit block of capacity \(a\), let \(c\) be its number of ones. The count has distance \(|c-c'|\) at most the original Hamming distance. Replacing the block by \(c\) prefix ones followed by zeros attains that lower bound and fixes both pin values. Thus a unit right block is exactly an integer coordinate in \([0,a]\). The same two operations on the input, restricting to prefixes and conversely precomposing with counting, prove equivalence on the full cube to a product of integer paths. Intermediate values must be kept. On the realizable domain copies agree and the only possible counts are \(0,a\). A general weighted partition need not have an isometric section of its attainable masses.

In mass coordinates let \(|x|=\sum_i x_i\) and \(d(x,z)=\sum_i|x_i-z_i|\). All subsequent distances use these units. On a cube or product of paths one can change coordinates successively along a shortest path. Thus it suffices to check the edges. On a proper subset the ambient distance is still the requirement. A shortest path within the subset, when available, justifies the same shortcut.

For equal weights the following folding agrees with the extension principle of \cite{ext}. We give the full proof to specify exactly how the grouping and the intermediate counts are used.
\begin{lem}[Compatible boxes]\label{lem:fold}
Start with a box of integer coordinates \(0\le x_i\le a_i\), each of step \(s_i\mid a_i\), with distinct regions. Partition the axes into groups of equal step within each group. Impose within each group
\[
 X_i\cap X_j=\varnothing\ \Longrightarrow\ x_ix_j=0,\qquad
 X_i\subsetneq X_j,\ x_i>0\ \Longrightarrow\ x_j=a_j .
 \tag{B}\label{eq:box}
\]
The resulting set \(K\) has a pin-preserving nonexpansive retraction from the box. It contains shortest paths in the ambient metric and is closed under coordinatewise median.
\end{lem}
\begin{proof}
For a disjoint pair subtract the smaller mass from both. This operation replaces \((u,v)\) by the positive and negative parts of \(u-v\), in that order. The distance between two results equals the absolute difference of the two scalar differences. For a nested pair transfer \(\min(x_i,a_j-x_j)\) from the smaller region to the larger. This is the same operation after reflecting the second coordinate. Both operations preserve the grid, fix every pin, fix \(K\) pointwise, and are nonexpansive. Sweep in a fixed order until all constraints hold, using a common number of sweeps for the finite box. A nontrivial move strictly decreases the lexicographic pair consisting of total mass and minus the sum of the masses times their region cardinalities. Termination follows.

The componentwise minimum of two points lies in \(K\). Descend from each to this minimum, removing excess in increasing order of region size. When a superset is lowered, no remaining positive proper subset in the group can require it full. This constructs the shortest path. Finally two properties each true of at least two out of three words hold together in some word, proving the two constraints for the median.
\end{proof}

In particular, step one throughout with a single group gives an exact reduction for the full unit problem. Taking \(s_i=a_i\) and grouping by equal weights gives a sufficient and necessary reduction for the full merged problem. Imposing \eqref{eq:box} across \emph{all} endpoint coordinates gives exactly the merged realizable domain. The shortest-path proof works across different steps without any modification. The retraction proof uses equal steps and cannot justify this last extension in general.

\subsection{What is scaled?}
Fix a left presentation \(L\). Our multiplier \(k\) keeps these bits and multiplies their weights by \(k\), with output counts in \([0,k\beta_j]\). It is equivalently a map into the original right box on a mesh of \(1/k\). Multiplying all weights while keeping both sets of bits unchanged would make no difference to contractivity. Replacing the left as well by \(k\sum_i\alpha_i\) independent unit inputs is another, stronger test. For instance the merged input cube of \(T_8\) has 27 bits, while its unit input cube has 38. On the realizable domain the two conventions agree at every scale.

\section{The tetrahedron obstruction}\label{sec:tetra}
\subsection{The interval lemma}
Say \(x\le z\) for componentwise order and set
\(\langle x,z\rangle_\wedge=\sum_i\min(x_i,z_i)\).
Suppose that \(p_A,q_A\) have the same mass. For any available input \(0\le x\le p_A\), contraction to \(0\) and \(p_A\) yields
\[
 |q_A|\le |f(x)|+d(f(x),q_A)\le |x|+d(x,p_A)=|p_A|.
\]
All inequalities are equalities. Thus \(|f(x)|=|x|\) and \(f(x)\le q_A\). If \(x\le z\le p_A\), then \(d(f(x),f(z))\le |z|-|x|\) forces \(f(x)\le f(z)\). Finally at any other balanced pin \(p_t\) we have
\begin{equation}
 \langle f(x),q_t\rangle_\wedge\ \ge\ \langle x,p_t\rangle_\wedge ,
 \label{eq:cover}
\end{equation}
since \(d(u,v)=|u|+|v|-2\langle u,v\rangle_\wedge\). These facts apply to subsets with ambient distances. We call them the mass, order and coverage rules.

In the \(A\)-blocks of \(T_8\) erase \(A,H\) and collect identical labels on each side separately. The relevant incidences are given in Figure~\ref{fig:tetra}. Interpret the parties \(B,\ldots,G\) as the six edges of a tetrahedron. Its four stars are input supports, and the opposite triangles are output supports.

\begin{figure}[ht]
\centering
\begin{minipage}{.34\linewidth}\centering
\begin{tikzpicture}[scale=.89,every node/.style={font=\small},edge/.style={line width=1.05pt,draw=teal},lab/.style={fill=white,inner sep=2pt,text=ink,font=\sffamily\bfseries\small}]
  \coordinate (0) at (0,3.72);
  \coordinate (1) at (-2.12,0);
  \coordinate (2) at (2.12,0);
  \coordinate (3) at (0,1.16);
  \draw[edge] (0)--node[lab]{B}(1)--node[lab]{G}(2)--node[lab]{D}(0);
  \draw[edge] (0)--node[lab]{F}(3);
  \draw[edge] (1)--node[lab]{E}(3);
  \draw[edge] (2)--node[lab]{C}(3);
  \foreach \v in {0,1,2,3} \node[circle,fill=ink,text=white,inner sep=2pt,minimum size=16pt] at (\v) {\v};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.63\linewidth}
\centering\small
\begin{tabular}{@{}cccc@{}}
\toprule
Vertex \(i\)&Star \(D_i\)&Triangle \(T_i\)&Capacity of \(T_i\)\\
\midrule
0&\(BDF\)&\(CEG\)&3\\
1&\(BEG\)&\(CDF\)&1\\
2&\(CDG\)&\(BEF\)&1\\
3&\(CEF\)&\(BDG\)&1\\
\bottomrule
\end{tabular}
\par\medskip\raggedright
Each input star has length two. The other inputs are the perfect matchings \(BC,DE,FG\), also of length two. Besides the triangles the outputs are the single edges \(B,D,F\) and the universal set \(U=BCDEFG\), all of capacity two.
\end{minipage}
\caption{The \(A\)-interval after erasing \(H\). Each selected output slot covers precisely its listed edges. A color \(i\) will mean one copy of \(T_i\).}
\label{fig:tetra}
\end{figure}

\subsection{Nineteen realizable words}\label{sec:forced}
Activate only the input terms
\[
 2ABDFH,\qquad ABEG+ABEGH,\qquad
 ACDG+ACDGH,\qquad ACEF+ACEFH.
\]
These are the four stars in order. Star \(0\) has levels \(0,2\).
Each other star has levels \(0,1,2\), taking the region containing
\(H\) first. All active regions meet at \(A\). The list of positive
terms on the first page shows that the only possible proper positive
superset of a star region is its own enlargement by \(H\). This gives
\(2\cdot 3^3=54\) realizable words below \(p_A\). Their distances are
the sums of the absolute level differences.

Write \(e_i\) for unit mass on star \(i\), so \(2e_0\) uses the whole
first input. Let \(i,j,k\) run through the permutations of \(1,2,3\).
The following words suffice.
\begin{center}
\small
\begin{tabular}{@{}clcr@{}}
\toprule
Word & Levels as a vector & Useful demand & Number\\
\midrule
\(V\)&\(e_1+e_2+e_3\)&\(H\) three times&1\\
\(P_{ij}\)&\(2e_i+e_j\)&edge \(ij\) three times&6\\
\(S_{ij}=S_{ji}\)&\(2e_0+e_i+e_j\)&\(H\) four times&3\\
\(Q_{ij}\)&\(2e_0+2e_i+e_j\)&edge \(0i\) four times&6\\
\(R_j\)&\(2e_i+e_j+2e_k\)&edge \(ik\) four times&3\\
\bottomrule
\end{tabular}
\end{center}
Here a demand is the input overlap in \eqref{eq:cover}. An edge of the
tetrahedron stands for its party label in Figure~\ref{fig:tetra}.

\begin{prop}\label{prop:forced}
Allow real counts of right terms in \([0,\beta_j]\). For any contraction
on these 19 words and the pins,
\[
 \frac13\ \le\ f_{ABDGH}(P_{12})\ \le\ \frac23 .
\]
Consequently no integral choice of the output at every word is possible.
\end{prop}
\begin{proof}
The interval rule restricts the output to the \(A\)-slots. Write
\(t_0,t_1,t_2,t_3\) for the triangle counts, in order
\(ACEG,ACDFH,ABEFH,ABDGH\).
The universal count from \(ABCDEFGH\) is at most two.
Put \(h=f_{ABH}\), and define
\[
 a_1=t_1,\qquad a_2=t_2+h,\qquad a_3=t_3+h,
 \qquad b_{ij}=t_k(P_{ij}) .
\]
Only the universal slots, the three split colors \(t_1,t_2,t_3\)
and \(h\) contain \(H\). Since each split color is at most one,
the \(H\) demands give
\begin{equation}
 \sum_{i=1}^3 a_i(V)\ge1,\qquad a_i(S_{ij})+a_j(S_{ij})\ge1 .
 \label{eq:h19}
\end{equation}
Indeed at \(S_{ij}\) discard up to two universal units and up to one
of \(t_k\). Each pair of \(a\)'s counts \(h\) at least once.

At \(P_{ij}\) only the universal slots and triangles \(0,k\) can cover
edge \(ij\). Hence \(t_0(P_{ij})+b_{ij}\ge1\). At \(Q_{ij}\) at most
one of the five output units can miss edge \(0i\). The masses \(t_0\)
and \(a_i\) all miss it. This is why \(h\), which covers \(01\), is
included only in \(a_2,a_3\). Since
\(P_{ij},S_{ij}\le Q_{ij}\), order gives
\[
 t_0(P_{ij})+a_i(S_{ij})\le1,
 \qquad b_{ij}\ge a_i(S_{ij}).
\]
Thus \(b_{ij}+b_{ji}\ge1\).

At \(R_j\) at most one output unit can miss \(ik\). Triangles \(i,k\)
and \(h\) miss that edge. Comparing \(R_j\) with \(P_{ij},P_{kj},V\)
gives the two bounds
\begin{equation}
 b_{ij}+b_{kj}\le1,\qquad b_{ij}+a_i(V)\le1.
 \label{eq:r19}
\end{equation}
The three lower bounds on unordered pairs of \(b\)'s and the three
upper bounds on column sums both count all six entries once. All six
bounds are equalities. Thus for \(u=b_{12}\),
\[
 (b_{ij})_{1\le i,j\le3}=
 \begin{pmatrix}
 - & u & 1-u\\
 1-u & - & u\\
 u & 1-u & -
 \end{pmatrix}.
\]
The second inequality in \eqref{eq:r19} now bounds every \(a_i(V)\)
by \(\min(u,1-u)\). Equation~\eqref{eq:h19} implies
\(1\le3\min(u,1-u)\). Finally \(b_{12}=t_3(P_{12})\) is the specified
output at the input with exactly \(ABEG,ABEGH,ACDGH\) active.
\end{proof}

For integral values, the ones in the matrix would form a directed
three-cycle. Each vertex would then have an outgoing one, forcing every
\(a_i(V)\) to vanish. For multiplier \(m\), writing \(z\) for the
integer count at \(P_{12}\) gives \(m\le3z\le2m\). The two exact sums
in \file{T8_interval.json} use 92 and 72 distinct inequalities,
respectively. The program \file{star_sums.py} constructs these sums
from the proof. At \(m=2\) they force \(z=1\). These bounds alone do
not rule out every odd multiplier.

\section{Proof and independent certificates}\label{sec:cert}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
There are three separate assertions to check. The obstruction is combinatorial. The proof of validity uses a table, and the proof of facet rank uses a list of graphs. The latter two computations are finite and exact.

\heading{Obstruction}
The term \(ABDGH\) has unit coefficient. Its output at \(P_{12}\)
would have to be zero or one. Proposition~\ref{prop:forced} excludes
both values even on realizable inputs. The presentation implications in
\S\ref{sec:maps} give all the other failures, including both full-cube
conventions \(\maptype{f}{Ln}{Rs}\) and \(\maptype{f}{Ls}{Rs}\)
of \cite[App.~A]{comb}.

\heading{Validity}
Double every left weight, keep the 27 inputs, and use \(2\beta_j\) unit
output bits for each right term. The file \file{T8.bits.gz} gives the
following exact check.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Pins & Realizable inputs & Weighted edges & Output bits & Distinct images\\
\midrule
9 & 820,608 & 6,863,104 & 100 & 37,904\\
\bottomrule
\end{tabular}
\end{center}
\noindent Index the supports in order of cardinality, then alphabetically,
as on the first page. Put support zero at the low bit of a mask.
Generate the compatible words by adjoining one bit at a time. Keep a
new bit if it occurs with each earlier bit at some terminal, allowing
different terminals for different pairs. Read the table in increasing
numerical mask order. Check each pin and, for each set bit \(i\), test the
edge to the mask with that bit cleared if that mask occurs. The population
count of the exclusive OR of the output words is at most \(2\alpha_i\)
on every tested edge. The shortest paths of Lemma~\ref{lem:fold} give
all ambient inequalities. Hence \(2T_8\) is valid by the cut argument,
and division by two proves validity of \(T_8\). Together with the obstruction
this proves the claimed minimum.

\heading{Rank}
The file \file{T8_tight.json} gives 254 nonnegative integer-capacity
graphs. They have at most 50 vertices and 125 edges each. Vertices
\(0,\ldots,7\) are \(A,\ldots,H\), vertex 8 is \(O\), and the rest are
bulk vertices. Recompute all \(254\cdot255=64{,}770\) minimum cuts.
For each graph, form a row of 255 entropies in cardinality then
alphabetical order. The resulting matrix \(M\) satisfies
\[
 M T_8^{\mathsf T}=0,\qquad
 \det M_{\widehat{ABCDEFGH}}=9\cdot 2^{270}.
\]
The hat deletes the last column. The row order is the one in the file.
All 254 vectors are therefore independent. The unit star with leaves
\(A,B,C,E\) and all other terminals isolated has slack 4, by substituting
\(S(I)=\min\{|I\cap ABCE|,4-|I\cap ABCE|\}\). Consequently
the cone has dimension 255 and the supported face has dimension 254.
\end{proof}

\subsection{How to check the proof}
Run \file{python verify_t8.py} from the verifier directory. It uses
the Python standard library, with no search software required. The
coefficient strings, all pins and the word order are reconstructed by the
script. After a one-line JSON header, the decompressed map contains
a 13-byte little-endian word for each input, with four unused high bits set
to zero. Output blocks run from low to high. The graph file stores
undirected triples of endpoints and capacity. The graph check uses
augmenting paths with a super-source and super-sink and verifies a cut
of the same value. The terminal capacities exceed the sum of all original
capacities. Fraction-free elimination retains the integer determinant
and checks every division.

A second test of the obstruction is available as
\file{python verify_t8.py obstruction}. It can be run without the two
data files. Here are the 19 words, written as levels on \(D_0,D_1,D_2,D_3\).
All other inputs are zero.
\begin{center}
\small\ttfamily
0111 0210 0021 0102 0120 0012 0201 2110 2011 2101\\
2210 2021 2102 2120 2012 2201 0122 0212 0221
\end{center}
\noindent At level one take the larger region, the one containing \(H\).
Check compatibility directly. Both pin distances between \(O,A\) are
14. Enumerate the \(2^{14}\) subsets of the actual output \(A\)-pin,
retaining exactly those of the required mass that satisfy all nine pin
bounds. Identical copies are separate bits in this test. The largest
remaining list has 54 entries. For each of the 171 pairs use its ambient
distance. Delete a label if some other list has no compatible partner.
A deletion preserves every global assignment. An empty list ends a branch.
When deletion stops, branch on each remaining value of a shortest
nonsingleton list. This exhausts the problem in five nodes including
the root. The test makes no symmetry assumption.

In the 54-word star box the obstruction is unique and minimal.
For each of its 19 words, \file{star_check.py} maps the other 53
words and all pins. In the entire 648-word realizable \(O,A\)
interval, 19 is still the minimum. The 19 partial maps checked by
\file{oa_check.py} have disjoint omission sets. Any 18 words avoid
one such set, so the corresponding map suffices. Every ambient
distance is checked directly. The global minimum remains open.

The same data give a compact SAT certificate. Introduce one Boolean
variable for each surviving label at each word, with a clause requiring
at least one and binary clauses forbidding two. For each ordered pair of
words and each label at the first, its selection implies the disjunction
of all compatible selections at the second. Omit a clause when all
labels at the second word are compatible. These constraints are equivalent
to choosing one image per word at the required distances. The resulting
\file{T8.cnf} has 346 variables and 9,434 clauses. Its refutation consists
of the three unit clauses \(-1,-2,-3\), in order, and the empty clause.
Each follows by reverse unit propagation. The program \file{t8_cnf.py}
reconstructs the variable dictionary and formula and checks all four
steps. The file \file{T8.drat} can also be checked directly with
\file{drat-trim}.

The Lean 4 theorem \file{T8.noIntegerContraction} gives a third,
formal check of the obstruction. It lists the actual input supports
with their weights and the 50 individual right supports. An input
assigns a natural number to each coordinate. For every pair of
coordinates, including a coordinate paired with itself, some terminal
must agree on both values. This simultaneously requires the endpoint
values and realizability. The output type even allows arbitrary
natural numbers in the 50 slots. On the interval, contraction forces
the relevant values to be zero or one. The theorem derives the
arithmetic bounds from the pins and ambient metric, and uses only
the standard Lean axioms of propositional extensionality, choice
and quotient soundness.

In the research archive, \file{T8.valid} proves the inequality on
finite integer-capacity graphs. It applies \file{T8.graph_validity}
to the doubled table after kernel checks of its domain, range, pins
and edges. Lean orders the \(A\)-slots first. The theorem \file{T8.facet}
certifies the cut values, tightness, integer independence and strict
witness. Its rank proof uses an integer right inverse up to a factor
of 192. These checks use only the same three axioms. Homogeneity and
continuity extend validity to real capacities, since each minimum is
over finitely many linear forms.

\subsection{How the example arose}
The starting point was the \(A\)-interval in Hippel\"ainen's \(F_7\),
\(V_7\) and \(V'_7\) \cite[\S5 and App.~C]{hip}.
The seven-party weights are two. Their midpoints occur on the full
unit cube but identical copies must agree on realizable inputs. Introducing
\(H\) allows a repeated region \(2AX\) to be replaced by \(AX+AXH\).
The word with just \(AXH\) then supplies a genuine midpoint. With \(H\)
isolated, \(T_8\) restricts to \(V'_7\) after collection. We searched
for signs and coefficients on the remaining supports subject to vanishing
Bell values, tested projections and tight graphs, and kept the
three required midpoints. These modifications of coefficients require
their own validity check.

The first 126 tight rows use the seven-party graph construction from
\cite{hiprepo} with an extra independent witness and an isolated \(H\).
The remaining rows were selected for increases in rank. For the doubled
map we used pin-distance bounds, propagation of pair constraints and
local changes of output labels. These heuristics are dispensable once
the certificates are in hand. In particular, no failed attempt to find
a map or to find a violating graph enters the proof.

\clearpage
\subsection{Arbitrarily many parties}
\begin{cor}
For every \(n\ge8\) there is a superbalanced facet with the same obstruction as \(T_8\) and least realizable multiplier two.
\end{cor}
\begin{proof}
Use balanced zero-lifting \cite[Thm.~5 and surrounding discussion]{avis}. Here is a direct rank argument. Append a fresh terminal \(Z\) with no incidence in any term. Validity follows by treating \(Z\) and \(O\) as a single terminal. The additional pin duplicates the purifier. Neither the full problem nor pairwise compatibility changes. Superbalance persists.

Old tight graphs with \(Z\) isolated give \(2^n-2\) independent rows with \(S(IZ)-S(I)=0\). For the \(2^n\) difference coordinates, including \(I=\varnothing\), assign the old named terminals the star weights \(1,2,\ldots,2^{n-1}\) in powers of two. Write \(W=2^n-1\) and \(w_I\) for subset sums. Assign \(Z\) weight \(W\) and \(O\) weight \(2t\) for \(t=0,\ldots,W\). Then
\[
 S(I)=w_I,\qquad S(IZ)-S(I)=W-2(w_I-t)_+.
\]
Balance makes these graphs tight. In subset-sum order, consecutive row differences are twice the indicators of successive final segments starting at \(1,\ldots,W\). The row at \(t=W\) is a nonzero constant. They span all \(2^n\) difference coordinates. This proves rank \(2^{n+1}-2\) and can be iterated. The same construction starting with full-rank old graphs instead of tight ones proves full dimensionality by induction from one named terminal.
\end{proof}

\paragraph{Verification materials.} The \href{https://github.com/suhanthiru/Math/tree/e08172f77f0d5804143e042c3b902fbb88ef5ae2/Fundamental\%20Holographic\%20Entropy\%20Inequality}{project repository at revision e08172f} contains the verifier, graph and map certificates, and Lean sources. Run \file{python verify_t8.py} from the project directory.
\paragraph{Contribution and disclosure.} Suhanraj Thirumal directed the project. OpenAI Codex carried out the mathematical investigation, proof discovery, formalization and automated checks, and generated the manuscript. Suhanraj Thirumal checked and understood part of the mathematical contribution. The automated checks do not constitute human peer review. This work is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}